\documentclass[11pt]{article}
\usepackage[margin=0.76in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\hypersetup{pdfauthor={Robert Hildebrand},pdftitle={A short proof of the (k+1)-slope theorem},
 pdfkeywords={slope theorem, group cuts, subadditivity, extreme functions}}
\begin{document}
\begin{center}
{\LARGE\bfseries A short proof of the $(k+1)$-slope theorem\par}
\vspace{6pt}
{\large Robert Hildebrand\par}
\vspace{3pt}
{\small Grado Department of Industrial and Systems Engineering, Virginia Tech\\
\href{mailto:rhil@vt.edu}{\texttt{rhil@vt.edu}}\quad $\cdot$\quad December 13, 2026\par}
\end{center}
The key observation is that a subadditive piecewise linear function records
\emph{all} its gradients near the origin through their support function.
For a simplex, the resulting cones determine the gradients up to translation
and a common scale. We use this to prove the theorem of Basu, Hildebrand,
K\"oppe and Molinaro \cite{BHKM} and then extend the argument to
Minkowski indecomposable polytopes.

\paragraph{Setting.}
Fix $b\in\R^k\setminus\Z^k$ ($b=-f$ in \cite{BHKM}).
A valid function $\pi:\R^k\to\R_+$ satisfies $\sum_i\pi(x_i)\ge1$
for every finite list with $\sum_i x_i\in b+\Z^k$.
It is minimal under pointwise comparison if no distinct valid function lies below it.
A feasible list is tight when the inequality holds at equality.
The function is extreme if it is never the midpoint of two distinct valid functions.
It is a facet if every valid function tight on all its tight lists equals it.
This implies extremality since both terms of a valid midpoint representation
must be tight on every such list.

\paragraph{What tight lists imply.}
Here is a direct reduction from the definitions.
For minimal $\pi$, if a list $R$ sums to $x$ modulo $\Z^k$, then
$\pi(x)\le\sum_{r\in R}\pi(r)$ (counting repetitions).
Otherwise one could lower the value at $x$ to that sum: replacing
every occurrence of $x$ by $R$ verifies validity. The empty list,
singletons and pairs yield $\pi(0)=0$, periodicity and subadditivity.
Truncating values at one preserves validity, so $\pi\le1$.

For each $x$, put $d=\pi(x)+\pi(b-x)\ge1$. If $d>1$, then
$\pi(x)>0$. Every feasible list containing $x$ costs at least $d$,
by applying the replacement bound to the remaining entries.
Dividing just the value at $x$ by $d$ therefore preserves validity:
on any affected list the new cost is at least the old cost divided by $d$.
This contradicts minimality. Thus every complementary pair is tight,
and $\pi(b)=1$.

Let $\psi$ be any valid function tight on all lists tight for $\pi$.
The singleton $(b)$ and complementary pairs give $\psi(b)=1$,
$\psi(0)=0$ and $0\le\psi\le1$. Comparing the feasible triple
$(x,y,b-x-y)$ with the tight pair $(x+y,b-x-y)$ shows that
$\psi$ is subadditive. Whenever $\pi(x+y)=\pi(x)+\pi(y)$, the triple
is also tight, so the same equality holds for $\psi$.
\paragraph{Geometric conventions.}
A function is genuinely $k$-dimensional if it cannot be written as
$u\circ T$ for a linear map $T$ with a nonzero kernel. Equivalently,
there is no $v\ne0$ such that $\pi(x+tv)=\pi(x)$ for all $x$ and all
real $t$. Indeed, a kernel vector gives such a direction, and an invariant
direction allows factorization through orthogonal projection onto $v^\perp$.

We use $\ip{x}{y}$ for the Euclidean inner product and
$\conv S$ for the set of all convex combinations of elements of $S$.
A vertex is a point that lies in no open segment between two distinct
points of the set. A $k$-simplex is the convex hull of $k+1$ affinely
independent points.
A polyhedron is an intersection of finitely many closed halfspaces.
A face is the empty set, the whole polyhedron, or its intersection
with a supporting hyperplane (a hyperplane meeting the polyhedron and
leaving it in one closed halfspace).
A polyhedral complex is a family of polyhedra closed under taking faces,
with any two members intersecting in a common face or the empty set.
Here complete means that the cells cover $\R^k$, pure means that every
cell lies in a $k$-dimensional cell, and locally finite means that
each point has a neighborhood meeting only finitely many cells.
Piecewise linear means affine on each closed maximal cell of a locally
finite, complete, pure polyhedral complex. Write $G$ for the finite set of
gradients on full-dimensional cells, so $\pi(x)=\ip{g}{x}+c$ on each such cell for some $g\in G$ and $c\in\R$. Write $P=\conv G$.

\begin{theorem}[{\cite[Theorem 7]{BHKM}}]
A genuinely $k$-dimensional piecewise linear minimal valid function $\pi$
with at most $k+1$ gradients has exactly $k+1$ gradients and is a facet.
\end{theorem}

\begin{proof}
\emph{The simplex.}
If all gradients had the same inner product with some $v\ne0$, then on every
line parallel to $v$ the function would be affine with that slope, by
subdivision of compact segments. Boundedness forces slope zero, so $\pi$
would factor through projection onto $v^\perp$, contrary to genuine
$k$-dimensionality. Thus $G$ affinely spans $\R^k$, and its at most $k+1$
points are exactly the vertices of a simplex.

\emph{The support function.}
For all sufficiently small $h$,
\begin{equation}\label{support}
 \pi(h)=\sigma_P(h):=\max_{g\in G}\ip{g}{h}.
\end{equation}
Indeed, choose one interior point $x_g$ of a cell for each gradient $g$.
Then $\pi(h)\ge\pi(x_g+h)-\pi(x_g)=\ip{g}{h}$ simultaneously for all $g$
when $h$ is small. Conversely, local finiteness and closedness exclude
all cells missing zero from some ball about zero. On each remaining cell
the affine formula has zero intercept. This proves \eqref{support} for
any finite $G$.

\emph{The competing function.}
Take $\psi$ as in the tight-list argument. For each vertex $g$ let
$C_g=\{h:\sigma_P(h)=\ip{g}{h}\}$ be its full-dimensional normal cone.
On $C_g$ within the ball in \eqref{support}, $\psi$ is additive whenever
the two arguments and their sum lie there. Hence
\begin{equation}\label{linear}
 \psi(h)=\ip{q_g}{h}\qquad(h\in C_g\text{ sufficiently small}).
\end{equation}
For detail, extend to $C_g$ by $F(u)=n\psi(u/n)$ for any sufficiently
large integer $n$. Subdivision into $mn$ parts shows independence of
$n$ by comparison with $m$, and a common denominator gives additivity.
Thus $F(u)-F(v)$ is well defined as a function of $u-v$ on
$C_g-C_g=\R^k$. This additive extension is bounded near zero by taking
$v$ fixed in the interior of the truncated cone and $u$ near $v$, since
$F=\psi$ there. It is therefore linear.

\emph{The common scale.}
For any two vertices $g,d$, the cones $C_g,C_d$ meet in a set spanning
$(g-d)^\perp$: a linear functional tying just these two vertices for
the maximum exists by affine independence, and small perturbations
within the hyperplane preserve the strict inequalities against all others.
Agreement in \eqref{linear} gives
\[
 q_g-q_d=\lambda_{gd}(g-d).
\]
Summing around any triangle of vertices forces its three multipliers
to agree, since two of its edge vectors are independent. All pairs
therefore have the same multiplier (there is only one pair if $k=1$).
Thus $q_g=a+\lambda g$ for some $a\in\R^k$ and $\lambda\in\R$.

\emph{Propagation.}
The continuous function
$\theta(x)=\psi(x)-\lambda\pi(x)-\ip{a}{x}$ vanishes near zero.
Indeed, continuity of $\psi$ at zero follows from the finitely many
formulas \eqref{linear}, and subadditivity gives continuity everywhere.
For $x$ interior to a cell of gradient $g$ and small $h\in C_g$,
\[
 \pi(x+h)-\pi(x)=\ip{g}{h}=\pi(h),
 \qquad\text{so}\qquad \theta(x+h)=\theta(x).
\]
Fix such an $h$ interior to $C_g$ with $x+h$ still interior to the cell.
For every $y$ close to $x$, the same argument from $y$ with increment
$x+h-y$ gives $\theta(y)=\theta(x+h)=\theta(x)$. Hence $\theta$ is
constant on each cell by connectedness and continuity. Subdividing any
segment from zero into finitely many cell pieces gives $\theta\equiv0$.
Boundedness of $\psi-\lambda\pi$ on every line gives $a=0$, and evaluation at $b$ gives $\lambda=1$.
\end{proof}

\section*{Beyond simplices}
For sets $A,B$, write $A+B=\{a+b:a\in A,b\in B\}$ and $tA=\{ta:a\in A\}$. A polytope (the convex hull of finitely many points) $P$ is Minkowski indecomposable if in every expression
$P=A+B$ as a Minkowski sum of polytopes each summand is a translate of
a nonnegative multiple of $P$, allowing a point.

Equivalently, represent a polytope $S$ by its support function
$\sigma_S(x)=\max_{s\in S}\ip{s}{x}$, a finite maximum of linear forms.
Then indecomposability says that in any identity $\sigma_P=F+H$
between such functions, $F(x)=\ip{a}{x}+\lambda\sigma_P(x)$ for
some $\lambda\ge0$. Indeed, maxima over a Minkowski sum separate,
and separation of a point from a closed convex set shows that its
support function determines a polytope.

\begin{theorem}
Let $\pi$ be a piecewise linear minimal valid function with finite gradient
set $G$. If $P=\conv G$ is full-dimensional and Minkowski indecomposable,
and every member of $G$ is a vertex of $P$, then $\pi$ is a facet.
\end{theorem}
\begin{proof}
The support function and competing function arguments above apply unchanged.
We replace the common scale argument. Set $Q=\conv\{q_g:g\in G\}$.
On $C_g$ we have $\sigma_Q(h)=\ip{q_g}{h}$: for any vertex $d$ choose
$x$ interior to the truncated $C_d$. For sufficiently small $t>0$,
\[
 t\ip{q_d}{h}=\psi(x+th)-\psi(x)\le\psi(th)=t\ip{q_g}{h}.
\]
Thus the support functions of $P$ and $Q$ are linear on the same cones.

We show directly that a small multiple of $Q$ is a summand of $P$.
For every generating ray $r$ of $C_g$ and every $d\in G$,
\[
 \ip{g-d}{r}\ge\varepsilon\ip{q_g-q_d}{r}
\]
for one common sufficiently small $\varepsilon>0$. Indeed, if the left
side vanishes then $r\in C_d$ and the right side vanishes too.
All remaining comparisons have positive left side and there are finitely
many. By conic combination the inequalities hold throughout $C_g$.
Consequently $R=\conv\{g-\varepsilon q_g:g\in G\}$ satisfies
$\sigma_R=\sigma_P-\varepsilon\sigma_Q$ on every cone. Support functions
determine compact convex sets, so $P=R+\varepsilon Q$.
Indecomposability gives $Q=a+\lambda P$ for some $\lambda\ge0$.
Hence $\psi(h)=\ip{a}{h}+\lambda\pi(h)$ near zero.
Every cell gradient is a vertex, so the propagation argument applies
to every cell and finishes the proof.
\end{proof}

The vertex hypothesis enters precisely in propagation. For a nonvertex
gradient the directions of equality in \eqref{support} for that gradient
may span only a proper subspace. The criterion makes no assertion that
an arbitrary indecomposable polytope occurs as a gradient polytope.

\paragraph{Lean verification.}
In the accompanying Lean~4 sources, \texttt{Slope.integerLattice} proves
Theorem~1 from finite-list validity and pointwise minimality.
It only requires a locally finite cover by closed convex cells with
nonempty interiors. The proof works for any additive subgroup in
\texttt{Slope.kPlusOne}. Theorem~2 is checked as
\texttt{Slope.indecomposable\_facet} in support-function coordinates.
The latter uses the local cell condition \texttt{Pieces} and represents a
vertex by a linear objective uniquely maximized there. The translations
between these geometric and functional definitions are mathematical
conventions here, outside the Lean statement.

\paragraph{How to check the proof.}
Open the \href{https://github.com/RobertHildebrand/AI-papers/tree/037cb100599f3ce049fdabe53f5c615dbc38086d/slope-theorem/lean}{Lean sources and replay instructions} or use the commands below
with Git and \href{https://github.com/leanprover/elan}{elan} installed.
The last command prints the statements and their axiom dependencies.
Expect only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
{\small
\begin{verbatim}
git clone https://github.com/RobertHildebrand/AI-papers.git
cd AI-papers
git checkout 037cb100599f3ce049fdabe53f5c615dbc38086d
cd slope-theorem/lean
lake update && lake exe cache get && lake build && lake env lean Audit.lean
\end{verbatim}
}
\paragraph{Use of artificial intelligence.}
Robert Hildebrand directed the work. Astra 6.3 wrote the manuscript.
OpenAI Codex prepared this version and reran the Lean checks.
No part of this alternative proof is claimed to have been checked and
understood by a human.

\end{document}